\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Quadratic equations and finite sets of integral points in multiquadratic extensions},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Quadratic equations and finite sets of integral points in multiquadratic extensions}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every computably enumerable Turing degree we construct a
computable totally real algebraic field over whose ring of integers
solubility of nondegenerate quadratic equations in each arity
at least three has that degree.
For the fixed binary form \(x^2-2y^2\), the set of represented
positive integers and its natural density both have the
prescribed degree, and the density can be arbitrarily close
to one.
We vary the completions at selected primes and remove the
ternary integral obstruction by a further quadratic extension.
At each stage we protect three projections of plane cubics so
that each distinct program output still contributes a finite
nonempty set of integral points.
Relativising the construction gives precisely the pairs
\((\mathbf d,\mathbf e)\) with \(\mathbf e\) computably
enumerable in and above \(\mathbf d\) as the degrees of
univariate root tests and solubility of one quadratic in at
most two variables over totally real multiquadratic fields.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
Can the decision problem for one quadratic equation have
a prescribed Turing degree over a ring where plane cubics
already encode every computably enumerable set?
How low can the degree of a single equation be if its
solubility is undecidable even among inputs with only
finitely many solutions? We answer both questions for
the ring of integers of one infinite algebraic extension.
The equations have ordinary integer coefficients. Their
solutions are allowed to lie in the larger ring.

Sun and Xie~\cite[Theorem 1.1]{SX} give representations with
four natural numbers or five ordinary integers. Shlapentokh
\cite{Sh103} studied definability and undecidability in
extensions of totally real fields. Ganz~\cite[Theorem 5.2(3)]{Ganz103}
gives a computable algebraic field with a decidable root
set and a complete decision problem for systems of quadratics
in three variables. For the existence of a field with
this completeness property, we reduce the system to the
single binary norm equation \(x^2-2y^2=P\) with the prime
\(P\) as input. Here the field is algebraic over \(\Q\),
totally real and has effective Northcott. Its decidable
membership in a computable algebraic closure gives a
decidable root set by factoring there. Ganz also obtains
a single binary test in Proposition~5.13(2) in a construction
using a transcendental extension. Our comparison concerns
the number of variables and equations in the algebraic case.
We also determine the possible pairs of degrees when the
second problem is restricted to single quadratics. Our
field varies with the target degrees.
The result leaves open the unrestricted three- and four-variable
problems over \(\Z\).

We use two results about integral points. B\'erczes,
Evertse and Gy\H{o}ry~\cite[Theorem 2.2]{BEG} give an
effective bound for a hyperelliptic equation over a fixed
number field with finitely many denominators allowed.
Levin~\cite[Theorem 4.3(b)]{Levin109} gives a geometric
description up to finitely many exceptions as the quadratic
extension varies. We use the effective bound to test each
candidate extension. The second result proves that these
tests eventually succeed without any computation of its
exceptional set.

\subsection{The equation and the result}
\begin{definition}\label{def:ell122}
Let \(W_j(e)\) be the set of distinct natural numbers printed
by program \(j\) on input \(e\), with \(0\in\mathbb N\).
A partition by outputs is a disjoint union of the entire
solution set into one nonempty finite set per member of
\(W_j(e)\). We ask that given an actual output its set
can be listed whenever the domain has decidable membership.
Fix a computable algebraic closure of \(\Q\).
For a number field \(E\), a finite set \(S\) of its finite
places and an algebraic extension \(K/E\), write
\(\mathcal O_{K,S}\) for the elements integral away from
the places over \(S\). Effective Northcott means that all
elements of absolute multiplicative height up to a given
rational bound can be listed.
\end{definition}

For \(m>1\), a prime \(p\) and \(0<r<p\), put
\begin{equation}\label{eq:basic122}
 \Phi_m(X,Y)=XY(X-Y)+Y-mX,\qquad Y=r+pV .
\end{equation}
We count total degree in the unknowns only.

\begin{restated}{th:ell122}

There is a computable totally real Galois extension \(L/\Q\)
with group \(\prod_{\mathbb N}C_2\) having the following
properties. For every number field \(E\) and finite \(S\),
the field \(EL\) has effective Northcott, and membership
in \(EL\) and in \(\mathcal O_{EL,S}\) is decidable.
Given \(E,S,j,e\) we can compute \(m,p,r\) in
\eqref{eq:basic122} so that for every ring
\[
                  \mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}
\]
the cubic \(\Phi_m(X,r+pV)=0\) in \(R^2\) has a partition
by the outputs of \(W_j(e)\). Each part contains four points
in \(\mathcal O_L^2\) forming a single Galois orbit, with
two quadratic coordinates generating a biquadratic field.

For totally real \(E\) and empty \(S\) the same parameters
work simultaneously for every \(k\ge1\) in the equations
\begin{equation*}
      \Phi_m(x_1^2+\cdots+x_k^2,r+pV)=0
                          \qquad\text{in }R^{k+1}.
\end{equation*}
They have degree five. Each part contains a point with
\(x_i=0\) for \(i>1\) and \(x_1,V\) generating distinct
quadratic fields.

The projective closure of the plane cubic is smooth.
All the displayed affine varieties are smooth and geometrically
integral, have real points and have points in \(\Z_q\) smooth
modulo \(q\) for every rational prime \(q\).
\end{restated}

For example, take \(m=132,p=41,r=3\). The origin of the
original cubic is removed over the ordinary integers by
\(Y=3+41V\). At \(h=7\) the identity
\(47^2-4\cdot132=41^2\) gives \(Y=44\) or \(3\).
Both yield integral \(V\). Put \(\xi=(7+3\sqrt5)/2\).
Then \(X=\xi^2\) satisfies \(X+1/X=47\), so these are
points over \(\Q(\sqrt5)\). This small example illustrates
the congruence. In the full construction one also forces
the second discriminant to have a new prime divisor of
odd valuation.

\begin{figure}[ht]
\centering
\(\begin{tikzcd}[column sep=huge,row sep=large]
 h\arrow[r,mapsto]\arrow[d,mapsto]&
 t=h^2-2\arrow[d,mapsto]\\
 \xi+\xi^{-1}=h\arrow[r,mapsto,"X=\xi^2"']&
 X+X^{-1}=Y+m/Y=t
\end{tikzcd}\)
\caption{Two quadratic equations give a point on the cubic.
The congruence at \(p\) makes \((Y-r)/p\) integral.
Other primes protect the previously assigned equations.}
\end{figure}

A program printing just one value on acceptance gives
undecidability under a finiteness promise. A quadratic
equation over this ring behaves differently. At a definite
form we can search by height, while in the indefinite case
a noncentral solution usually gives infinitely many by units.
We bound the exceptional binary solutions separately and
use Hensel's lemma to control denominators over arbitrary
subrings.
We prove this distinction in Corollary~\ref{cor:frontier122}. We use a
computable choice of \(m,p,r\) throughout and make no claim
of polynomial dependence on \(j,e\).

\subsection{Two uses of the same field}
In the construction of Theorem~\ref{th:ell122} we can
also choose the local fields. At some primes we preserve
complete splitting until a specified finite set has
appeared in an enumeration. At every other prime
we prescribe the final completion independently of
that enumeration. The two tasks use different primes.
\begin{definition}\label{def:mark123}
For a computably enumerable set \(W\subseteq\mathbb N\)
let \(\mathcal C(W)\) denote the following problem. A finite
set \(I\subseteq\mathbb N\) is accepted if \(I\subseteq W\).
We include a separate always negative input \(\bot\), and
the empty set is always affirmative. A many-one reduction
is a computable map preserving both answers. Thus
\(\mathcal C(W)\) and \(W\) have the same Turing degree
and \(\mathcal C(W)\) is closed under effective finite
conjunctions.

Write \(U_p\) for the extension of \(\Q_p\) obtained by
adjoining the square roots of all elements of \(\Q_p^\times\).
It is of degree four at odd \(p\) and eight at two.
For a multiquadratic Galois extension \(L/\Q\) write \(L_p\)
for the local compositum inside \(U_p\), independent of the
place. Its local degree is finite even when \(L\) is infinite.
\end{definition}

For an integer \(r\ge1\) write \(\mathcal Q_r(A)\) for the
existence problem for one polynomial of degree two with
quadratic part of rank exactly \(r\), over the ring \(A\).
We allow arbitrary linear and constant terms and any number
of variables. We use coefficients in \(A\), given as algebraic
numbers. The statements below about integer coefficients refer
to the restriction to \(\Z\). Testing the input format and
rank is effective when the coefficient domain has decidable
membership. The lower bounds use only integer coefficients.

\begin{restated}{th:dec123}

Let \(W,L\) be as in Theorem~\ref{th:mark123}. For every
number field \(E\), set \(K=EL\) and
\(A=\mathcal O_{K,S}\) for any finite set \(S\) of finite
places of \(E\). The following hold.
\begin{enumerate}
\item For each \(r\ge3\), \(\mathcal Q_r(A)\) is many-one
equivalent to \(\mathcal C(W)\). This remains true for
nondegenerate quadratic parts in exactly \(r\) variables
with integer coefficients, even on smooth geometrically
integral equations. The upper reduction also works for the
union over \(r\ge3\).
\item Over the field \(K\), \(\mathcal Q_2(K)\) and
\(\mathcal Q_3(K)\) are many-one equivalent to
\(\mathcal C(W)\), with the same restrictions allowed.
The problem for all single quadratics over \(K\) has this
same many-one degree. For rank at least four over \(K\)
it is decidable.
\item For every unital ring
\(\mathcal O_L\subseteq R\subseteq K\), \(\mathcal C(W)\)
reduces to each of \(\mathcal Q_2(R),\mathcal Q_3(R)\) by
the same smooth integer equations for fixed \(E\). With
decidable membership of \(R\), these two problems are
computably enumerable complete when \(W\) is.
Over every \(\mathcal O_L\subseteq R\subseteq L\) the
binary lower reduction can use the single equation
\(x^2-2y^2=P\) with only the prime \(P\) varying.
All lower reductions can be chosen injective.
\end{enumerate}
All equivalences are for fixed \(E,S\). The upper procedure
in (1) is uniform in \(E,S\) by a finite nonadaptive set of
queries to \(W\). For \(S=\varnothing\) the many-one
reduction itself is uniform.
\end{restated}

For the integral upper bound the important case has rank
three. We apply the integral representation theorems of
Colliot-Th\'el\`ene and Xu~\cite{CTX} in finite layers.
In the isotropic case at an allowed place, the sum of the
local obstruction values becomes zero after a further
quadratic step. For the lower bound, at a split marker
\(P\) with \(2\) nonsquare modulo \(P\), the valuation of
any nonzero \(x^2-2y^2\) is even. At \(P=13\), for example,
adjoining \(\sqrt{78}\) gives
\(13^2-2\cdot78=13\). This calculation illustrates the
effect at one prime. Lemma~\ref{lem:free123} lets us
impose all other conditions as well, with a different
choice of square root.

For this one form we can also give an exact description
for every integer target. The following statement uses the
markers defined in Theorem~\ref{th:mark123}, each carrying
a finite input of \(\mathcal C(W)\) or \(\bot\). A negative
marker is one with a negative input.
\begin{restated}{th:density123}

Given \(W\) and a rational \(\epsilon>0\), one can take
the field \(L\) in Theorems~\ref{th:mark123}
and~\ref{th:dec123} with the following additional properties.
Let \(\mathcal B\) be the set of markers \(P\) with negative
input for which \(2\) is a nonsquare modulo \(P\).
Let \(L'/L\) be any finite extension of odd degree, including
degree one. For every unital ring
\(\mathcal O_L\subseteq R\subseteq L'\) and every
\(n\in\mathbb Z\setminus\{0\}\),
\begin{equation*}
  (\exists x,y\in R)\ x^2-2y^2=n
  \quad\Longleftrightarrow\quad
  v_P(n)\ \text{is even for all }P\in\mathcal B .
\end{equation*}
Zero is represented. For \(n\in\Q^\times\) the same criterion
holds with the additional requirement \(n\in R\).

For integer inputs the represented set is many-one
equivalent to \(\mathcal C(W)\), independently of \(R,L'\).
The lower reduction is injective and uses only positive
prime inputs. The natural density of the represented
positive integers exists and equals
\begin{equation*}
       \delta=\prod_{P\in\mathcal B}\frac P{P+1}
                 >1-\epsilon .
\end{equation*}
The real number \(\delta\), given by rational approximations
with certified errors tending effectively to zero, has
exactly the Turing degree of \(W\).
\end{restated}

The same field also suffices for representations in more
variables under an additional real constraint. Put
\(A(u,Y)=u(u-m)Y^2+m^2(1-u)\) and \(G(u,Y)=u^2+Y^2\).
For \(h\ge1\) take
\[
          M=p(m^2-1)(16hm^2+1).
\]
Thus \(M\) is prime to \(m\), divisible by \(p\), and
\(M>16hm^2\). Moreover \(6\mid mM\). Choose \(d_1=1\), and independently choose
\(d_i\in\{1,M\}\) for \(2\le i\le h\). Let \(s\) be the
number of indices with \(d_i=M\). Put
\begin{equation*}
 \begin{aligned}
    B(\mathbf Z)&=\sum_{i=1}^h(MZ_i^2-d_i Z_i),\\
    F(u,V,\mathbf Z)&=A(u,r+pV)+G(u,r+pV)B(\mathbf Z).
 \end{aligned}
\end{equation*}
Its total degree in the \(h+2\) unknowns is four. The
coefficients are integer polynomials in the three computed
parameters \(m,p,r\). The dependence of those parameters on
the program and input remains computable.

\begin{restated}{th:lift123f}

Take the field \(L\) from Theorem~\ref{th:ell122}.
Given a totally real number field \(E\), a finite set \(S\)
of finite places of \(E\), a program \(j\) and an input \(e\),
compute \(m,p,r\) for this entry by that theorem. For each
\(h\ge1\), equation \eqref{eq:lift123f} with \(F=0\) gives
a partition by outputs of \(W_j(e)\) over every common ring
\[
                 \mathcal O_L\subseteq R\subseteq\mathcal O_{EL}
\]
when \(S=\varnothing\). More generally, with the parameters
for \(E,S\), one can take \(u,V\) in any ring
\(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}\),
keeping the \(Z_i\) in \(\mathcal O_{EL}\). The lists are
effective for decidable domains. Over the full upper rings
the projection to the original cubic has exactly \(2^s\)
lifts per point, in particular one when all \(d_i=1\).

Every such quartic is smooth and geometrically integral
as an affine hypersurface. Its real zeros have bounded
projection onto all \(h\) added coordinates. For every finite
set of rational primes there are infinitely many rational
points integral and smooth modulo all those primes at once.
\end{restated}

\subsection{Allowing a noncomputable root test}
We finally allow a noncomputable field. The oracle for
the root problem can then carry information of its own.
\begin{definition}\label{def:relative123}
Let \(\operatorname{Root}(K)\) be the set of univariate
integer polynomials with a root in \(K\).
Write \(\mathcal H_{2,2}(K)\) for solubility over \(K\) of
one integer polynomial in at most two variables of total
degree at most two. Write \(\mathcal H_{\infty,2}(K)\)
for the analogous problem without a variable bound.
For sets \(B,V\subseteq\mathbb N\) say that \(V\) is
computably enumerable in and above \(B\) if \(B\le_T V\)
and \(V\) can be enumerated with oracle \(B\).
\end{definition}

\begin{restated}{th:spect123}

As \(K\) ranges over totally real multiquadratic extensions
of \(\Q\), the pairs
\[
  \big(\deg_T\operatorname{Root}(K),\
       \deg_T\mathcal H_{2,2}(K)\big)
\]
are exactly the degrees of pairs \(B,V\) with \(V\)
computably enumerable in and above \(B\). The same statement
holds with \(\mathcal H_{\infty,2}\) in place of
\(\mathcal H_{2,2}\).

Each pair is realised simultaneously by one such \(L\).
For this realisation the following also have degree
\(\deg_T V\).
\begin{enumerate}
\item The set of positive primes represented by \(x^2-2y^2\)
over \(L\), the set of represented positive integers, and its
natural density, which can be required to exceed \(1-\epsilon\)
for any prescribed rational \(\epsilon>0\).
\item The corresponding sets and density over \(\mathcal O_L\).
\item Solubility over \(\mathcal O_L\) of nondegenerate
quadratics with integer coefficients in each fixed arity
\(r\ge3\).
\end{enumerate}
Writing \(\operatorname{HTP}\) for unrestricted solubility
with integer coefficients and \(B'\) for the Turing jump,
one can also require
\[
 V\le_T\operatorname{HTP}(L)\le_T B',
 \qquad\operatorname{HTP}(\mathcal O_L)\equiv_T B'.
\]
The latter degree is already attained by single equations
of degree at most three in at most two variables.
\end{restated}

\section{Three projections of the cubic}

Set \(s=X-Y\). Solving \(\Phi_m=0\) with one of \(X,Y,s\)
fixed gives three quadratic equations with discriminants
\begin{equation}\label{eq:disc122}
\begin{aligned}
 D_X(X)&=(X^2+1)^2-4mX^2,\\
 D_Y(Y)&=(Y^2+m)^2-4Y^2,\\
 D_s(s)&=(s^2+1+m)^2-4m .
\end{aligned}
\end{equation}
For the third equation substitute \(X=Y+s\) to obtain
\(sY^2+(s^2+1-m)Y-ms=0\). In each projection a zero
leading coefficient gives just the origin. The first
discriminant is separable since \(m\ne0,1\). On \(X\ne0\)
the curve is isomorphic to the corresponding open of
\(Z^2=D_X(X)\) by \(Z=2XY-X^2-1\). At the origin
\(\Phi_Y=1\). The points at infinity are the three
distinct simple intersections in the directions of the
axes and the diagonal. Thus the projective cubic is smooth,
hence geometrically integral of genus one.

\begin{lemma}\label{lem:directions122}
Fix a number field \(J\) and finitely many allowed denominator
places. The integral points away from these places on
\(\Phi_m=0\) over \(J\) are effectively listable.
For all but finitely many quadratic extensions \(J'/J\),
every new such point over \(J'\) has at least one of
\(X,Y,X-Y\) in \(J\). Moreover, suppose an odd rational
prime \(q\) splits completely in \(J\), both \(m,1-m\)
are nonsquares modulo \(q\), and no denominators over
\(q\) are allowed. If \(J'/J\) ramifies above \(q\),
there is no new point of any of those three kinds.
\end{lemma}
\begin{proof}
Use the effective hyperelliptic bound of B\'erczes, Evertse
and Gy\H{o}ry~\cite[Theorem 2.2]{BEG} on \(Z^2=D_X(X)\),
recover \(Y\) and test integrality. Check the origin separately.

After a fixed finite enlargement of the places, affine
integral points are integral relative to the three points
at infinity. Indeed the projective model with this divisor
and the affine identification extend away from finitely
many primes. Levin~\cite[Theorem 4.3(b)]{Levin109},
with three rational boundary points and degree two,
puts all but finitely many new conjugate pairs in fibres
of degree-two maps to the line taking the boundary into
two values. The two conjugates are distinct, so a map
of degree one could not occur. Two boundary points must
form a fibre. If the third is \(A\), the conjugate pair
plus \(A\) is linearly equivalent to a line section.
The plane coordinates give the full space of sections by
Riemann--Roch. Hence the line joining the conjugates passes
through \(A\). The three possible directions give precisely
the three projections in the statement. Each exceptional
new point determines its own quadratic extension.

At the stated prime neither \(D_X\) nor \(D_s\) can vanish
in the residue field since \(m\) is a nonsquare. For \(D_X\)
use also \(D_X(0)=1\). The factors of \(D_Y\) are
\((Y\pm1)^2-(1-m)\), so \(D_Y\) cannot vanish either.
If a projected coordinate is old and integral at a ramified
place, the quadratic extension generated by the point would
be obtained by adjoining a square root of a unit there.
This is impossible at an odd ramified place.
\end{proof}

\begin{lemma}\label{lem:sums122}
For every \(k\ge1\), \eqref{eq:many122} defines a smooth
geometrically integral variety. If \(J\) is totally real
and \(X=\sum x_i^2\) in its ring of integers, then each
\(H(x_i)^2\le H(X)\), for absolute multiplicative height \(H\).
\end{lemma}
\begin{proof}
At a singularity either some \(x_i\ne0\), contradicting
smoothness of the cubic, or \(X=0\), where \(\Phi_Y=1\).
For geometric integrality work over algebraically closed
constants. Over the function field of the cubic the generic
fibre has equation \(\sum x_i^2=X\). For \(k=1\) this
is irreducible since \(X\) has a simple zero at the origin.
For \(k\ge2\) its homogenisation has rank \(k+1\ge3\).
The coordinate ring embeds in its generic fibre ring since
the equation is monic in \(x_1\) over the polynomial ring
over the cubic in the remaining variables. This proves
integrality. The height estimate follows at all real
embeddings by positivity and at finite places by integrality.
\end{proof}

\subsection{A congruence at a split prime}

For an integer \(m>1\) define
\[
        d(h)=h^2-4,\qquad B_m(h)=(h^2-2)^2-4m.
\]
Write \(M_m\) for the splitting field over \(\Q\) of \(B_m\)
with the square roots of \(d(\alpha)\) for all four roots
\(\alpha\) adjoined. It is Galois and unramified outside
\(2m(m-1)\). Indeed one adjoins \(\sqrt m\), then the
square roots of \(2\pm2\sqrt m\) and \(-2\pm2\sqrt m\).
The two products within each pair equal \(4(1-m)\).
In particular \(B_m\) is separable.

\begin{lemma}\label{lem:mark122}
Suppose \(J\) is a number field with \(\sqrt m\notin J\),
and fix finitely many denominator places. We can find an
arbitrarily large prime \(p\) and \(0<r<p\) such that
\(\Phi_m(X,r+pV)=0\) has no solution in the given ring
of integers with denominators. All the local assertions of
Theorem~\ref{th:ell122} hold for the cubic and its lifts.
One can further prescribe \(h\bmod p^2\) ensuring
\begin{equation}\label{eq:p122}
   d(h)\not\equiv0\bmod p,\quad
   p^2\mid B_m(h),\quad h^2-2\equiv 2r\bmod p .
\end{equation}
\end{lemma}
\begin{proof}
List the old points by Lemma~\ref{lem:directions122}.
Every value \(Y^2-m\) in this finite list is nonzero.
Take \(p>7\) splitting completely in \(M_m\), away from
\(2m(m-1)\), the allowed denominator primes and the
rational primes under the supports of all those values.
Chebotarev~\cite{Cheb51} gives arbitrarily many choices.
Take a root \(h_0\) of \(B_m\) modulo \(p\), and put
\(r\equiv(h_0^2-2)/2\bmod p\). Then \(r^2\equiv m\bmod p\).
No old point can meet the congruence on \(Y\). Lifting
\(h_0\) as a simple root gives \eqref{eq:p122}.

Away from \(p\) and over the reals take the origin in
the original coordinates. The derivative in \(V\) is \(p\).
At \(p\), choose \(\xi\) modulo \(p\) satisfying
\(\xi^2-h_0\xi+1=0\), possible since \(d(h_0)\)
is a nonzero square there. Then
\(X=\xi^2,\ Y=r\) satisfies the cubic, since
\(X+1/X=h_0^2-2=Y+m/Y\) in the residue field.
Moreover \(X\ne\pm1\) since \(m\not\equiv1\bmod p\).
The derivative in \(X\) is \(XY(1-X^{-2})\) there.
This is a unit, also after multiplication by \(2\xi\)
in the lift with \(x_1=\xi\) and the other \(x_i=0\).
Hensel's lemma gives the required local points.
\end{proof}

The same identities provide global points. For an integer
\(h>2\) with \(B_m(h)>0\), define
\begin{equation}\label{eq:pair122}
 \xi=\frac{h+\sqrt{d(h)}}2,\qquad X=\xi^2,\qquad
 Y=\frac{h^2-2+\sqrt{B_m(h)}}2 .
\end{equation}
The elements \(\xi,Y\) are integral by their monic quadratic
equations. Under \eqref{eq:p122} the coordinate
\(V=(Y-r)/p\) is integral as well. Indeed
\(\sqrt{B_m(h)}/p\) is integral, two is a unit at \(p\),
and there is no denominator elsewhere. We have identically
\[
               X+1/X=h^2-2=Y+m/Y.
\]
Changing either square-root sign gives another point.
The problem is to introduce both roots without creating
points on any of the other assigned cubics.

\section{Two successive quadratic extensions}

We use a finite list of active indices \(i\), each specifying
\(E_i,S_i,j_i,e_i\), its assigned \(m_i,p_i,r_i\), and
two distinct primes \(u_i,v_i>7\) satisfying
\begin{equation}\label{eq:private122}
  u_i\Vert m_i,\qquad v_i\Vert(m_i-1).
\end{equation}
The primes of distinct indices are disjoint. Write \(F\) for
the current totally real multiquadratic field, \(J_i=E_i F\),
and \(J_i^*\) for its normal closure over \(\Q\).
The two primes of \(i\) are unramified in \(J_i^*\) and
divide no \(m_l(m_l-1)\) for \(l\ne i\). We also keep
them distinct from every \(p_l\).

At the assignment of a new index, take fresh primes as in
\eqref{eq:private122}, avoiding all preceding supports
and all ramification of the new \(J_i^*\). More precisely,
choose the primes first, then prescribe \(m_i\equiv u_i\bmod
u_i^2,\ m_i\equiv1+v_i\bmod v_i^2\), and \(m_i\equiv2\)
at every earlier pair. The Chinese remainder theorem
allows \(m_i>1\). The valuation at \(u_i\) ensures
\(\sqrt{m_i}\notin J_i\). Now use Lemma~\ref{lem:mark122}
to assign \(p_i,r_i\) away from all these primes.
The absence of old solutions holds even in the upper ring
of the index at this stage.

\begin{lemma}\label{lem:primes122}
Suppose the selected index has parameter \(m\).
For each other active index \(i\) there are arbitrarily
large rational primes splitting completely in \(M_mJ_i^*\)
at which both \(m_i\) and \(1-m_i\) are nonsquares.
\end{lemma}
\begin{proof}
The indicated compositum is unramified at \(u_i,v_i\).
The two square classes are independent over that field,
as is seen by their valuations at places over the two
primes. On the extension obtained by adjoining both
square roots, take the automorphism fixing the compositum
and changing both signs. All conjugates have the same
restrictions on these two rational quadratic fields.
Chebotarev gives the primes, which can be found by testing.
\end{proof}

\begin{lemma}\label{lem:twostep122}
At any selected index with parameter \(m\), one can pass
effectively to
\[
        F'=F(\sqrt{d(h)},\sqrt{B_m(h)})
\]
for some integer \(h>2\) satisfying \eqref{eq:p122} and
\(B_m(h)>0\), with the following properties.
\begin{enumerate}
\item The degree over each \(J_i\) after compositum is
four and both steps are real over \(F\). Every prime in
\eqref{eq:private122} stays unramified in its designated
normal closure.
\item None of the cubics at the other indices acquires
a new solution in its upper ring.
\item At every active index every new element of \(E_i F'\)
has height larger than an arbitrarily prescribed bound.
\end{enumerate}
\end{lemma}
\begin{proof}
First choose a prime \(q_i\) for each other index by
Lemma~\ref{lem:primes122} and another such prime \(s_i\).
Choose also two extra primes \(q_*,s_*\) splitting completely
in \(M_m\), as large as required below. Take all chosen
primes distinct, larger than seven, avoiding all current
denominator primes, all ramification of the active normal
closures, all \(p_i,u_i,v_i\) and all prime divisors of
the active \(2m_i(m_i-1)\).

Use the following congruences on an initial integer \(h_1\).
\begin{enumerate}
\item At each \(q_i\) and \(q_*\), take \(h_1\equiv2+q\bmod q^2\)
with \(q\) the prime in question. Thus \(q\Vert d(h_1)\).
\item At each \(s_i\) and \(s_*\), start with a simple root
of \(B_m\) modulo the prime \(s\), and take a lift with
\(s\Vert B_m(h_1)\). Then \(d(h_1)\) is a nonzero
square modulo \(s\) by splitting in \(M_m\).
\item Use the assigned congruence at the selected \(p\)
in Lemma~\ref{lem:mark122}. At each \(u_i,v_i\) avoid
the roots of \(d\,B_m\). This monic polynomial has degree
six, less than the prime.
\end{enumerate}
The Chinese remainder theorem permits arbitrarily large
\(h_1\). For each such choice let \(F_1=F(\sqrt{d(h_1)})\).
The extra prime \(q_*\) ramifies at all places of each
\(J_i\) over it, so this is a new quadratic step over
every active field. For each other index, \(q_i\) rules
out all three projections of a new point by
Lemma~\ref{lem:directions122}. Reject the choice if any
other index nevertheless has a new point, comparing the
effective lists over \(J_i\) and \(E_i F_1\).
On rejection change \(q_*\), making it larger and unramified
in all previously rejected composita for this step, and
solve the congruences again. This produces distinct
quadratic extensions over each old \(J_i\). Only finitely
many are exceptional by Lemma~\ref{lem:directions122}.
The first search terminates.

Now \emph{fix} \(F_1\) and let \(N\) be the product of
the moduli used for \(h_1\). Put
\[
  \xi_1=(h_1+\sqrt{d(h_1)})/2,\qquad
  h_n=\xi_1^n+\xi_1^{-n}.
\]
Here \(h_n\) is a rational integer by the trace recurrence.
We can take infinitely many \(n>0\) with \(h_n\equiv h_1\bmod N\),
by taking \(n\equiv1\) modulo the order of
\(\left(\begin{smallmatrix}h_1&-1\\1&0\end{smallmatrix}\right)\)
in \(\mathrm{GL}_2(\Z/N\Z)\). The integers \(h_n\) grow
strictly. Also
\[
      d(h_n)=d(h_1)
       \left(\frac{\xi_1^n-\xi_1^{-n}}{\xi_1-\xi_1^{-1}}\right)^2
\]
with the quotient a nonzero integer by the same recurrence.
Thus the first square class stays fixed.

Take \(h=h_n\) large enough that \(B_m(h)>0\).
At every \(s_i\) and \(s_*\) its valuation is one.
In particular \(s_*\) is unramified in all the first
composita and forces the second step to be quadratic.
Each \(s_i\) still splits completely in \(E_iF_1\).
Consequently it excludes all three projections for its
index at this second step. Test as before whether any
other cubic acquires a new point.

For termination it is essential that the first field is
now fixed. Each rational square class of \(B_m(h_n)\)
occurs only finitely often, since for a fixed squarefree
integer \(a\) the quartic \(aZ^2=B_m(h)\) has only
finitely many integral points by \cite[Theorem 2.2]{BEG}.
Restriction of rational square classes to any fixed number
field has finite kernel, since the field has only finitely
many quadratic subfields. Thus over each \(E_iF_1\)
any one exceptional extension accounts for only finitely
many trials. This proves termination and the first two
assertions, including preservation of the designated
unramified primes by the congruences in (iii).

For the last assertion consider either step \(J(\sqrt A)/J\)
and its extra prime \(l\), which is unramified in \(J\)
and divides \(A\) exactly once. For a new element \(\alpha\)
and its relative conjugate \(\alpha'\), the element
\(z=(\alpha-\alpha')^2\) is \(A\) times a square in \(J^\times\).
It has odd valuation at every place over \(l\).
Writing \(h_{\rm abs}=\log H\), the product formula gives
\[
 \log l\le 2h_{\rm abs}(z)\le
                   8h_{\rm abs}(\alpha)+4\log 2 .
\]
For the first inequality sum the absolute local logarithms
above \(l\) with their normalised weights. For the second,
use the height inequality for a difference. This works for
both steps with the same prescribed height threshold, which
settles the last assertion.
\end{proof}

\section{The common field}
\begin{theorem}\label{th:ell122}
There is a computable totally real Galois extension \(L/\Q\)
with group \(\prod_{\mathbb N}C_2\) having the following
properties. For every number field \(E\) and finite \(S\),
the field \(EL\) has effective Northcott, and membership
in \(EL\) and in \(\mathcal O_{EL,S}\) is decidable.
Given \(E,S,j,e\) we can compute \(m,p,r\) in
\eqref{eq:basic122} so that for every ring
\[
                  \mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}
\]
the cubic \(\Phi_m(X,r+pV)=0\) in \(R^2\) has a partition
by the outputs of \(W_j(e)\). Each part contains four points
in \(\mathcal O_L^2\) forming a single Galois orbit, with
two quadratic coordinates generating a biquadratic field.

For totally real \(E\) and empty \(S\) the same parameters
work simultaneously for every \(k\ge1\) in the equations
\begin{equation}\label{eq:many122}
      \Phi_m(x_1^2+\cdots+x_k^2,r+pV)=0
                          \qquad\text{in }R^{k+1}.
\end{equation}
They have degree five. Each part contains a point with
\(x_i=0\) for \(i>1\) and \(x_1,V\) generating distinct
quadratic fields.

The projective closure of the plane cubic is smooth.
All the displayed affine varieties are smooth and geometrically
integral, have real points and have points in \(\Z_q\) smooth
modulo \(q\) for every rational prime \(q\).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:ell122}]
Start at \(F=\Q\) and assign one new index at every stage,
enumerating all data \(E,S,j,e\). Dovetail the computations.
Serve each new distinct output at each index exactly once
in a fair queue, at most one per stage. At a service use
Lemma~\ref{lem:twostep122}. At the \(n\)-th service require
a height threshold at least \(2^n\), and larger than
\(H(X)^{1/2}\) for all old cubic solutions of the totally
real integral entries. There are finitely many of them and
we can compute rational upper bounds. By Lemma~\ref{lem:sums122}
no old sum-of-squares decomposition problem, of any length,
can then gain a solution. Integrality and integrality away
from fixed places both descend in extensions.

Take the set of all new upper-ring solutions at the selected
index as the part for its output. This includes any acquired at
the intermediate step. It is finite, and by \eqref{eq:pair122}
it contains four points with both coordinates quadratic.
Indeed \(X-X^{-1}=\pm h\sqrt{d(h)}\), and the two new
square classes are independent even over the previous
active fields. These points remain in every intermediate
ring in the theorem. Taking \(x_1=\xi\), \(x_i=0\) for
\(i>1\) gives the announced points in every arity.
To list a part for a fixed length decompose the new \(X\)
values over the final field of that service by the height
bound in Lemma~\ref{lem:sums122}. Intersect the upper-ring
lists with the requested domains. No other index gains
solutions, and no index had a solution at assignment.
Every point in the union appears at a finite stage.
Simulating up to the service of a given actual output
computes its finite list when the membership tests are
available.

Infinitely many outputs are served, and both square classes
added at every service are independent of the preceding
ones. Hence the union \(L\) is totally real with the claimed
Galois group. After the assignment of any index with base
\(E\), the growing height thresholds give a computable
finite layer containing every element of \(EL\) below a
specified height. In a number field of degree \(d\) over
\(\Q\), minimal polynomials of height-bounded elements
have coefficients bounded by \(2^d\max(1,H)^d\) for a
height bound \(H\), by expansion in the conjugates.
Enumerating these polynomials and testing their roots gives
the desired lists. This also decides membership by taking
a height bound for the proposed element. The remaining
denominator tests take place in a finite layer. The geometry
and local assertions were proved above.
\end{proof}

\begin{example}\label{ex:markers122}
Consider \(m=132\) and a different parameter \(m_i=306\),
with pairs \(11,131\) and \(17,61\), respectively.
We illustrate the local calculations, independently of the
old point lists and the fields in a particular run.
Take \(p=41,\ r=3\). At \(h=7\) we have
\(h^2-2=47\equiv6\bmod41\) and \(B_m(7)=1681=41^2\).
Moreover \(d(7)\equiv4\bmod41\). For the two other primes
the congruences are
\[
\begin{array}{c|r|r|r}
 & h & d(h) & B_m(h)\\ \hline
 q=101 & 103 &404\bmod101^2 & *\\
 s=421 & 66 &162^2\bmod421 &169242\bmod421^2
\end{array}
\]
Here \(404=4\cdot101\) and \(169242=402\cdot421\).
At both primes \(306\) and \(-305\) are nonsquares.
For instance \(h=4014994000512681010\) meets these
three conditions modulo the prime squares and avoids
the roots of \(dB_m\) at all four designated primes.
The file \path{verification122/elliptic122.py} checks
each condition and the three discriminant identities.
No acceptance of a field layer follows from this example.
\end{example}

\section{A degree threshold under a finiteness promise}

\begin{proposition}\label{prop:lower122}
Let \(K\) be an algebraic extension of \(\Q\) with effective
Northcott. Let \(R\subseteq K\) be a unital subring with
decidable membership. For a single polynomial of degree
at most two over \(R\), in any positive number of variables,
one can compute a finite list of zeros in \(R\) containing
all the zeros if their number is finite. In particular,
existence is decidable under a finiteness promise.
\end{proposition}
\begin{proof}
Handle constants directly and test the roots in one variable.
Assume henceforth that there are at least two variables.
If the linear term vanishes on a nonzero radical direction
of the quadratic part, scale this direction into \(R\)
and translate a solution by integer multiples of it.
In the other singular case a radical coordinate occurs
linearly with nonzero constant coefficient. Solve for it
and vary another coordinate, starting at the given solution.
The original coordinates are polynomials in the variation
parameter, with constants in \(R\) and other coefficients
in its fraction field. Taking integer multiples of a common
nonzero denominator in \(R\) gives infinitely many solutions
from one. Thus we can return the empty list in these cases.

Now complete the square over the coefficient field \(J_0\),
writing the equation as
\[
          q(t)=t^{\mathsf T} B t=k,\qquad t=x-x_0 ,
\]
with \(B\) symmetric and invertible. Always test the centre
\(x_0\). We give a computable height bound for every other
solution when the zero set is finite.

If \(k=0\), a noncentral solution generates infinitely
many by scaling about the centre by \(1+hn\), where
\(n\in\Z\) and \(0\ne h\in R\) clears the denominators of
\(x_0\). We may assume \(k\ne0\).

Suppose \(x\ne x_0\) is a solution. Let \(J\) be the number
field generated by the coefficients and coordinates of \(x\). Let \(A\) be the ring these elements generate over \(\Z\), and
\(D\) the set of finite places of \(J\) at which some generator
has a pole. Then for some positive integer \(N\),
\begin{equation}\label{eq:conductor122}
         N\mathcal O_{J,D}\subseteq A\subseteq\mathcal O_{J,D}.
\end{equation}
Indeed \(A\mathcal O_J=\mathcal O_{J,D}\). The fractional
ideal generated over \(\mathcal O_J\) by one and the generators
is a product of negative prime powers with support \(D\).
All its powers lie in \(A\mathcal O_J\) and their union
is \(\mathcal O_{J,D}\). An integral basis of \(\mathcal O_J\)
lies in the rational span of \(A\) since \(\Q A=J\).
Clearing denominators gives \eqref{eq:conductor122}.

If \(q\) is isotropic at any infinite place or any place in
\(D\), we will produce an infinite orbit in \(R\), with one binary
exception specified below.
At the chosen completion take a hyperbolic plane on which
the orthogonal projection of \(t\) is nonzero. Indeed the
isotropic vectors span the whole space. If \(e,f\) are
isotropic with bilinear pairing one, then
\(e+z-q(z)f/2\) is isotropic for every \(z\) perpendicular
to both. Choose an isotropic vector pairing nontrivially
with \(t\) and complete it to a hyperbolic pair.
Nondegeneracy, splitness and nonzero projection are open
conditions on the pair of basis vectors. For splitness
use that the negative determinant is a nonzero square.
Approximation gives a plane over \(J\) satisfying these
conditions at the chosen place. In dimension at least three
we can require at the same time that the plane be nonsplit
over \(J\). At another finite place of odd residue characteristic
with good reduction, prescribe an anisotropic plane modulo
that place. Indeed choose a vector of nonzero norm and
then a vector in its nondegenerate perpendicular space with
norm making the negative determinant a nonsquare. A
nondegenerate form of rank at least two over an odd finite
field represents every nonzero scalar, by intersecting two
suitably translated and scaled square sets of size \((q_v+1)/2\) in
the field of size \(q_v\). Lift the pair and apply weak
approximation at the two places.

Over \(J\) the plane form is a scalar multiple of the
norm of a quadratic \'etale algebra. Its group of norm-one
units, allowing poles only above \(D\), has positive rank except in the case below.
In the field case subtract the two ranks given by the
unit theorem~\cite[Theorem 5.11]{Cheb51}. The difference
counts the places splitting among the infinite places and
\(D\), and the norm image contains the squares of the base
units. In the split algebra use
\((\varepsilon,\varepsilon^{-1})\) with \(\varepsilon\)
a unit of infinite order in \(\mathcal O_{J,D}\). By
the same rank formula the only exception has \(D\) empty
and \(J=\Q\) or an imaginary quadratic field. By our
choice of plane this exception can arise only in dimension
two, with \(q\) split over \(J\).

Multiply the projected component by powers of a norm-one
unit of infinite order and fix the orthogonal complement.
In the original coordinates, the displacement from \(x\)
is a fixed \(J\)-linear function of the unit power minus
one. Clear denominators in the images of an integral
basis of the quadratic algebra over \(\Z\) before
localisation by an integer \(M_0>0\). This basis spans the
localised integral algebra over \(\mathcal O_{J,D}\).
Infinitely many powers are one modulo \(NM_0\) in that
algebra since the quotient is finite. The displacements
then lie in \(N\mathcal O_{J,D}\) coordinatewise. Hence
the points belong to \(R\) by \eqref{eq:conductor122}.
They are distinct even for a nonzero component on a split
isotropic line. This proves the orbit assertion when the unit exists.

The binary exception admits a separate effective bound.
Factor \(q=\ell_1\ell_2\) into independent linear forms
over its splitting field over \(J_0\), of degree at most
two over \(J_0\). This field embeds over \(J_0\) into any
exceptional \(J\). Choose an integer \(C>0\) so that
both affine forms \(C\ell_i(x-x_0)\) have integral coefficients.
As \(D\) is empty, their values are nonzero algebraic
integers in \(J\) with product \(C^2 k\).
In \(\Q\) and imaginary quadratic fields every nonzero
algebraic integer has modulus at least one at every embedding.
Thus both values have modulus at most \(|C^2 k|\) at that
embedding. Inverting the two linear forms and taking the
maximum over embeddings gives an effective height bound
for the integral \(x\). In the binary case include this
search whenever the bound could apply, regardless of whether
the unknown \(J\) is exceptional.

Outside this exception a finite zero set with a noncentral
solution forces
all embeddings of \(J\) to be real and the form to be
definite at each. Using the finitely many embeddings of
\(J_0\) gives effective bounds for the absolute values
of all conjugates of \(x\), by positive definite linear
algebra. If \(J_0\) has a complex place or an indefinite
real place only the centre and the preceding exceptional
case need be tested.

It remains to bound denominators without knowing \(D\).
Choose an integer \(M\ge1\) making
\[
       MB,\quad M(2B)^{-1},\quad Mx_0,\quad Mk
\]
integral in \(J_0\). At a place \(v\in D\) use the
maximum norm and the absolute value extending the usual
one on \(\Q_p\). If \(\|t\|_v>|M|_v^{-3}\), divide
\(t\) by a largest coordinate \(t_i\) to obtain \(y\)
of norm one. Then
\[
 |M q(y)|_v\le\|t\|_v^{-2}<|M|_v^6,\qquad
 \|2MB y\|_v\ge |M|_v^2 .
\]
The second bound follows by applying \(M(2B)^{-1}\).
Hensel's lemma in a coordinate of largest derivative
produces a zero of \(Mq\) congruent to \(y\) modulo the
maximal ideal, hence nonzero. This would give the infinite
orbit just excluded. Thus \(M^3x\) is integral at \(D\)
and also outside \(D\) by definition. Together with the
real bounds this gives a computable height bound independent
of \(J,D\). Use effective Northcott in \(K\), followed by
membership and equation tests, to finish the list.
\end{proof}

The proof bounds the heights in a finite zero set using
only the polynomial, uniformly in the subring, even before
assuming effective Northcott or decidable membership.
The split exception is necessary. For instance \(xy=1\)
has just two points in \(\Z^2\), neither at the centre.

\begin{corollary}\label{cor:frontier122}
For each \(E,S\) of Theorem~\ref{th:ell122} and every
intermediate ring \(R\) there with decidable membership,
even among single equations promised to have finitely many
solutions over \(R\), two variables and degree three suffice
for undecidability. Neither one variable of arbitrary degree
nor degree at most two in arbitrary dimension suffices
under this promise. The upper bound holds with smooth
projective plane closure and smooth local integral points
everywhere.
\end{corollary}
\begin{proof}
Use a program printing one value exactly upon acceptance of
an input to a complete computably enumerable problem. There
are then finitely many solutions in every case. For one
variable test each algebraic root. For the degree lower
bound apply Proposition~\ref{prop:lower122} with \(K=EL\).
\end{proof}

There is no corresponding claim here about a single
quadratic on arbitrary inputs with infinite solution sets.
Nor does the construction replace the algebraic integers
in its two coordinates by ordinary integers.
\section[Quartics with bounded real projections]{Quartics in arbitrary dimension with bounded real projections}
\label{sec:lift123f}

The cubic of Theorem~\ref{th:ell122} gives a degree-five
equation in every arity by replacing a coordinate by a sum
of squares. We first change its plane model. The new quartic
has a nonnegative leading form and its negative part grows
at most quadratically. This allows us to add any number of
coordinates in degree four. We will also obtain infinitely
many rational points integral and smooth at any prescribed
finite set of primes simultaneously.

\subsection{A change of plane model}

Use \(m,p,r\) from Theorem~\ref{th:ell122}, and write
\(Y=r+pV\). In particular \(m>4\) by \eqref{eq:private122},
\(p>7\) and \(p\nmid m(m-1)\). Set
\begin{equation}\label{eq:model123f}
 A(u,Y)=u(u-m)Y^2+m^2(1-u),\qquad G(u,Y)=u^2+Y^2 .
\end{equation}

\begin{lemma}\label{lem:model123f}
Over every characteristic-zero field the equations
\(\Phi_m(X,Y)=0\) and \(A(u,Y)=0\) are isomorphic by
\[
             u=1+X(X-Y),\qquad X=uY/m .
\]
They correspond bijectively over any integrally closed
domain of characteristic zero. Over \(\mathbb R\) one has
\(A\ge-m^2G/4\).
\end{lemma}
\begin{proof}
The cubic says \(Yu=mX\) for the displayed \(u\).
Conversely \(A=0\) gives \(X^2-XY=u-1\) for \(X=uY/m\).
These identities give both compositions, even when \(Y=0\).
In the fraction field of the domain the inverse coordinate
\(X\) satisfies the monic equation \(X^2-YX+1-u=0\).
Finally,
\[
       A+\tfrac14m^2G=(u-m/2)^2Y^2+\tfrac14m^2(u-2)^2 .
\]
\end{proof}

For \(h\ge1\) take
\[
          M=p(m^2-1)(16hm^2+1).
\]
Thus \(M\) is prime to \(m\), divisible by \(p\), and
\(M>16hm^2\). Moreover \(6\mid mM\). Choose \(d_1=1\), and independently choose
\(d_i\in\{1,M\}\) for \(2\le i\le h\). Let \(s\) be the
number of indices with \(d_i=M\). Put
\begin{equation}\label{eq:lift123f}
 \begin{aligned}
    B(\mathbf Z)&=\sum_{i=1}^h(MZ_i^2-d_i Z_i),\\
    F(u,V,\mathbf Z)&=A(u,r+pV)+G(u,r+pV)B(\mathbf Z).
 \end{aligned}
\end{equation}
Its total degree in the \(h+2\) unknowns is four. The
coefficients are integer polynomials in the three computed
parameters \(m,p,r\). The dependence of those parameters on
the program and input remains computable.

\begin{theorem}\label{th:lift123f}
Take the field \(L\) from Theorem~\ref{th:ell122}.
Given a totally real number field \(E\), a finite set \(S\)
of finite places of \(E\), a program \(j\) and an input \(e\),
compute \(m,p,r\) for this entry by that theorem. For each
\(h\ge1\), equation \eqref{eq:lift123f} with \(F=0\) gives
a partition by outputs of \(W_j(e)\) over every common ring
\[
                 \mathcal O_L\subseteq R\subseteq\mathcal O_{EL}
\]
when \(S=\varnothing\). More generally, with the parameters
for \(E,S\), one can take \(u,V\) in any ring
\(\mathcal O_L\subseteq R\subseteq\mathcal O_{EL,S}\),
keeping the \(Z_i\) in \(\mathcal O_{EL}\). The lists are
effective for decidable domains. Over the full upper rings
the projection to the original cubic has exactly \(2^s\)
lifts per point, in particular one when all \(d_i=1\).

Every such quartic is smooth and geometrically integral
as an affine hypersurface. Its real zeros have bounded
projection onto all \(h\) added coordinates. For every finite
set of rational primes there are infinitely many rational
points integral and smooth modulo all those primes at once.
\end{theorem}

\begin{proof}
At a real zero \(G\) is positive, since \(A(0,0)=m^2\).
Hence the lemma gives the uniform bound
\begin{equation}\label{eq:real123f}
    \sum_{i=1}^h (Z_i^2-d_i Z_i/M)\le m^2/(4M)<1/64 .
\end{equation}
Completion of squares proves boundedness. For a point in
one of the stated domains the inequality holds at every
embedding of a finite totally real field of definition.
Take the normalised trace. For \(d_i=1\) one has
\[
       Z_i^2-Z_i/M\ \ge\ Z_i^2/2-1/(2M^2).
\]
If \(Z_i\ne0\), the normalised trace of \(Z_i^2\) is at
least one by the arithmetic-geometric mean inequality and
integrality of its norm. Thus the summand has normalised
trace greater than \(1/4\). For \(d_i=M\) the summand
\(v=Z_i(Z_i-1)\) is an algebraic integer with every conjugate
at least \(-1/4\). If nonzero its normalised trace is at
least \(1/2\). Indeed each conjugate \(x\) satisfies
\(|x|\le x+1/2\), and the arithmetic mean of the absolute
values is at least one by the norm. It follows from
\eqref{eq:real123f} that \(Z_i=0\) when \(d_i=1\), and
\(Z_i\in\{0,1\}\) when \(d_i=M\).

These choices give exactly \(2^s\) lifts of \(A=0\).
The ring \(\mathcal O_{EL,S}\) is integrally closed, as is
seen by working in a finite layer. Apply Lemma~\ref{lem:model123f}
over this ring and use the lists of Theorem~\ref{th:ell122}.
For an intermediate ring intersect the resulting lists
with the requested domains. Each retains the images of the
four distinguished points of \eqref{eq:pair122} because the
forward change of coordinates is polynomial over
\(\mathbb Z\). This also proves the common-ring assertion.
We do not need the intermediate rings to be integrally closed.

For smoothness we may work in \((u,Y,\mathbf Z)\) over
\(\overline{\mathbb Q}\). At a common zero of \(A,G\),
we have \(Y\ne0\), and on \(G=0\) we have
\[
          A=-(u^2-m)(u^2-mu+m).
\]
The roots are distinct for \(m>4\). Indeed the second
factor has discriminant \(m(m-4)\), and a common root
would give \(u=2,\ m=4\). The coordinate \(u\) is a
parameter on \(G=0\) there. Thus the gradients of \(A,G\)
are independent and \(\nabla A+B\nabla G\ne0\).

When \(G\ne0\), the \(Z_i\)-derivatives at a singularity
would give \(Z_i=d_i/(2M)\) for all \(i\). Put
\[
              C=\sum_i d_i^2/(4M).
\]
The remaining singularity conditions would give a singular
point of
\[
       A-CG=\big(u(u-m)-C\big)Y^2+m^2(1-u)-Cu^2=0 .
\]
At \(Y=0\) the last quadratic in \(u\) has discriminant
\(m^4+4Cm^2>0\). Otherwise both the coefficient of \(Y^2\)
and the constant term must vanish. This implies
\((u^2-m)(u^2-mu+m)=0\) and \(C=u(u-m)\).
The only positive candidate is \(m(1+\sqrt m)\).
But \(C=h/(4M)<1\) when \(s=0\), and \(C\ge M/4>m(1+\sqrt m)\)
when \(s>0\). Thus there is no singularity.

For geometric integrality complete the squares over
\(\overline{\mathbb Q}(u,Y)\), obtaining
\[
          \sum_i (Z_i-d_i/(2M))^2=(C-A/G)/M .
\]
The right side has a simple pole along either linear
factor of \(G\), since \(A(0,0)\ne0\). For \(h=1\)
this excludes a square. For \(h\ge2\) the homogenised
quadric has rank \(h+1\ge3\). The coefficients of \(F\)
as a polynomial in the \(Z_i\) are coprime because
\(\gcd(A,G)=1\), so the same irreducibility holds in the
polynomial ring.

Finally use the section \(u=0\) with \(Z_i=0\) for \(i>1\).
With \(W=Y Z_1\) the equation reduces to
\(m^2+MW^2-YW=0\). For any positive integer \(W\) set
\begin{equation}\label{eq:section123f}
        Y=\frac{m^2+MW^2}{W},\quad
        V=\frac{Y-r}{p},\quad Z_1=\frac W Y .
\end{equation}
At \(p\) take \(W\equiv m^2/r\bmod p\). This gives
\(Y\equiv r\bmod p\) and \(F_{Z_1}\equiv-Y^2\not\equiv0\bmod p\).
At every other prescribed prime \(q\), choose \(W\) a unit
with \(m^2+MW^2\not\equiv0\bmod q\). Such a choice is
automatic for \(q\mid mM\), which includes two and three,
since \(m,M\) are coprime. At all other primes at most
two of the \(q-1\) nonzero residues are excluded.
If \(q\mid m\) then \(MZ_1\equiv1\bmod q\), so
\(F_{Z_1}=Y^2(2MZ_1-1)\) is a unit.
For \(q\nmid m\), still with \(q\ne p\), if \(q\ne2\)
the derivative \(F_V=-2pm^2/Y\) on this section is a
unit. At two with \(m\) odd use \(F_{Z_1}\) again.
The Chinese remainder theorem provides infinitely many
choices of \(W\) meeting all these conditions, recovered
from the points by \(W=Y Z_1\).
\end{proof}

\begin{example}\label{ex:lift123f}
Use the local parameters \(m=132,\ p=41,\ r=3\) of
Example~\ref{ex:markers122}. Take \(1688=7+41^2\) as the
trace parameter in \eqref{eq:pair122}. The two radicands
are \(2849340\) and \(8118749832436\). They have independent
square classes. The four choices give four different
values of \(u\) under \eqref{eq:model123f}. The accompanying
finite check also evaluates \eqref{eq:section123f} at the
first 26 primes simultaneously, including 41. The example
checks the identities without asserting admission of the
specified field to the tower.
\end{example}

\subsection{Why degree three cannot give this bounded projection}

\begin{proposition}\label{prop:projection123f}
Let \(K/\mathbb Q\) be totally real with effective Northcott
and let \(R\subseteq\mathcal O_K\) be a unital subring with
decidable membership. Consider a polynomial over
\(\mathbb Z\) of degree at most three in any positive
number of variables. Suppose some nonzero rational linear
form is bounded on its real zero set. Under the promise
of finitely many zeros over \(R\), one can list them all.
Neither the form nor a bound need be supplied.
\end{proposition}
\begin{proof}
Use Proposition~\ref{prop:lower122} for degree at most two
and ordinary root tests in one variable. For a cubic in
at least two variables, enumerate primitive integral linear
forms and positive integer bounds. Test each proposed
bound on the real zero set by real quantifier elimination.
The hypothesis guarantees termination. In fact one can
restrict the search for the form to a finite list.

Indeed, make a primitive form the first coordinate \(t\)
by an integral unimodular change and call the remaining
coordinates \(\mathbf y\). If the leading cubic restricted
to \(t=0\) were nonzero, choose a real vector \(\mathbf a\)
on which this restriction is nonzero. For every real \(t\)
the polynomial evaluated at \((t,x\mathbf a)\) would be
a cubic in \(x\), and so would have a real zero. This
contradicts boundedness. Thus the form divides the leading
cubic. Factorisation over \(\mathbb Q\) and a real
quantifier test for boundedness of each rational linear
factor can therefore also decide the projection hypothesis.

For every \(R\)-point, all conjugates of the first coordinate
are subject to the same real bound, since the coefficients
are rational and the coordinates are totally real. Integrality
bounds the finite contributions to height, so effective
Northcott gives a finite list of possible values of \(t\).
Test membership in \(R\). At each remaining value the
polynomial has degree at most two in \(\mathbf y\), by the
divisibility just proved. Each fibre has finitely many
\(R\)-points under the promise. Use
Proposition~\ref{prop:lower122} in each fibre and undo the
unimodular change.
\end{proof}

Consequently for the full \(\mathcal O_L\) of
Theorem~\ref{th:lift123f}, in every arity at least three,
degree four is the exact threshold for undecidability
under both a finiteness promise and a bounded nonzero
rational linear projection of the real locus. For the
upper bound take a program printing one value exactly
when it accepts. The additional promises of smoothness,
geometric integrality and simultaneous local solubility
in Theorem~\ref{th:lift123f} remain available.
Removing the projection hypothesis changes the question,
as the plane cubic of Theorem~\ref{th:ell122} illustrates.

\section[Prescribing local degrees]{Prescribing local degrees while keeping the cubic representations}
\label{sec:mark123}

We can change a completion without giving a point to any
assigned cubic. This gives a way to control quadratic
equations independently of the finite sets of witnesses
introduced for the cubics. We use positive square roots
throughout, so the extension remains totally real.

\begin{theorem}\label{th:mark123}
Given an enumeration of \(W\), we can construct a field \(L\)
as in Theorem~\ref{th:ell122}, retaining all the conclusions
of Theorems~\ref{th:ell122} and~\ref{th:lift123f}, with
the following further properties.

There are disjoint recursive sets of primes called designated
primes and markers. Each marker \(P\) has a computable
input \(I\) of \(\mathcal C(W)\) and positive integers \(D,C\)
with \(D\) a nonsquare unit at \(P\). We have either
\(C=P+D\) or \((D,C)=(2,1)\).
For any \(I\) and any finite list of number fields, one can
find arbitrarily large such \(P\) splitting completely in
every field on the list. For the empty list we can
in addition require \((D,C)=(2,1)\). We have
\[
 L_p=\begin{cases}
 \text{the unramified quadratic extension of }\Q_p
                  &p\text{ designated},\\
 \Q_p             &p\text{ a marker with negative input},\\
 U_p              &\text{otherwise}.
 \end{cases}
\]
Every marker is odd. For an affirmative marker there are
\(x,y\in\mathcal O_L\) satisfying
\begin{equation}\label{eq:norm123}
                      x^2-Dy^2=PC .
\end{equation}
For a negative marker and a number field \(E\) in which
\(P\) splits completely, even
\[
                 x^2-Dy^2=PC(1-Dz^2)
\]
has no solution in \(EL\).
\end{theorem}

\subsection{Quadratic steps with no new points}

We use the active data and notation from
Lemma~\ref{lem:twostep122}. Designated primes are precisely
the \(u_i,v_i\) in \eqref{eq:private122}. They must remain
unramified in \(J_i^*\) for their own index. A marker is
called pending until its input has been accepted and the
steps for it performed. Only finitely many indices and
primes have been assigned at any one stage.

\begin{lemma}\label{lem:free123}
At any finite stage we can adjoin a positive rational
square root, with specified local square classes of the
radicand at finitely many rational primes. At designated
primes require unit classes. This step can be made quadratic
over each active \(J_i\), introducing no solutions on any
active cubic over its upper ring and no new elements of
height below a prescribed bound in any active compositum.
\end{lemma}
\begin{proof}
In addition to the specified local conditions choose, for
each active \(i\), a fresh odd prime \(q_i\) split completely
in \(J_i^*\) with \(m_i\) and \(1-m_i\) nonsquares modulo
\(q_i\). This is the proof of Lemma~\ref{lem:primes122}
with just \(J_i^*\) as base. Include a further arbitrarily
large prime \(q_*\) unramified in all active fields and
the current layer. These primes avoid all previous local
conditions, designated primes and denominator primes.
Prescribe valuation one at them. Square classes are open,
so the Chinese remainder theorem gives a positive integer
\(A\) satisfying the conditions. At two one may fix a
valuation of zero or one and an odd part modulo eight.

At \(q_i\), Lemma~\ref{lem:directions122} excludes a new
point in any of the three projections. Compare the finite
lists at each index before and after the step. On any new
point reject the candidate, increasing \(q_*\) and avoiding
all primes ramified in the preceding rejected composita
at this step. As in Lemma~\ref{lem:twostep122}, these are
distinct quadratic extensions over every active field.
Only finitely many can fail. The height estimate of that
lemma applies using \(q_*\). The argument works also with
no active indices, by taking \(q_*\) large and unramified
in the current layer.
\end{proof}

\subsection{Assigning the local data}

Enumerate the number fields inside the fixed computable
algebraic closure, using their defining data. Schedule all
inputs \(I\) of \(\mathcal C(W)\) infinitely often, independently
of their answers. At stage \(s\ge1\), assign a marker
\(P>\max(s,11)\) for the scheduled input. Take it split
completely in the current layer, the first \(s\) number
fields and all current \(M_{m_i}\) of the cubic construction.
Call these markers of the first kind.
Avoid all earlier markers, designated primes, the supports
of the previous \(D,C\), all current \(p_i\) and the supports
of \(2m_i(m_i-1)\). Chebotarev supplies such primes.
Choose a positive \(D\) nonsquare modulo \(P\), with
\(D\) and \(C=P+D\) units at all preceding markers and
designated primes. This omits at most two classes at each
such odd prime. The Chinese remainder theorem suffices.

Assign also a second marker for that input, with the same
size and avoidance conditions. For this second kind take
\(D=2,C=1\). In place of the splitting conditions above
require splitting in the current layer \(F\) and in all
\(\Q(\sqrt{1-m_i})\), and inertia in \(\Q(\sqrt2)\).
These conditions are compatible. The field \(F\) does not
contain \(\sqrt2\). At each quadratic adjunction a new
odd prime, unramified in the previous field, ramifies,
so that step could not be the adjunction of \(\sqrt2\).
Moreover the classes of the \(1-m_i\) are independent
modulo squares over \(F(\sqrt2)\), by the odd valuation
of \(1-m_i\) at \(v_i\) and the unit valuations of the
other classes there. Thus Chebotarev again applies. This
second sequence allows the same norm form at all inputs.

Assign one new cubic index as in the proof of
Theorem~\ref{th:ell122}. Choose the new pair \(u_i,v_i\)
larger than \(s\), avoiding all markers and all supports of
the assigned \(D,C\), in addition to the previous restrictions.
Also require
\[
                      m_i\equiv-3\pmod P
\]
at every assigned marker. The congruences for \(m_i\)
remain compatible because the primes are distinct.
The prime \(p_i\) of Lemma~\ref{lem:mark122} must avoid
all assigned markers. At every pending \(P\) and for every
active parameter \(m\) the number \(1-m\) is a nonzero
square modulo \(P\). For an older \(m\) at the second kind of marker this was
imposed directly. For an older \(m\) at a marker of the first kind use splitting
in \(M_m\) and the product \(4(1-m)\) in its definition.
For a later \(m\) use \(1-m\equiv4\bmod P\).

In each ordinary service of the cubic construction insist on
\begin{equation}\label{eq:trace123}
                 h_1\equiv 2+P^2\pmod {P^3}
           \qquad\text{at every pending }P .
\end{equation}
Use fresh auxiliary primes away from every assigned marker.
Include the extra moduli in the period of the trace recurrence
in Lemma~\ref{lem:twostep122}. Both at the first trial and
after the recurrence we have
\[
        d(h)/P^2\equiv4\pmod P,\qquad
        B_m(h)\equiv4(1-m)\pmod P .
\]
Thus both quadratic steps split at each pending marker.
The preservation of all designated primes is unchanged.

Apply Lemma~\ref{lem:free123} to give each newly designated
prime its unramified quadratic completion, using a nonsquare
unit there. At stage \(s\), if \(s\) is a prime which is neither designated
nor a marker, use the lemma to adjoin a basis of the local square
classes at \(s\), one class per step. For odd primes a
nonsquare unit and the uniformiser suffice, and at two
one can use \(-1,2,5\). Always impose the trivial class at
every pending marker and unit classes at all designated
primes. Each future special prime exceeds its stage. Hence
by stage \(p\) it is decidable whether \(p\) is a marker,
a designated prime or neither, independently of whether any
marker will ever be activated.

\subsection{Introducing a solution of the norm equation}

\begin{proof}[Proof of Theorem~\ref{th:mark123}]
In addition to the preceding steps, at stage \(s\) inspect
the first \(s\) steps of the enumeration of \(W\).
For each pending \(P\) whose input is now known to be
affirmative, do the following once, in increasing order.
Use as the new radicand
\[
                    A=(x^2-PC)/D .
\]
Take \(x\equiv P\bmod D\). This gives \(A\in\Z\)
since \(C\equiv P\bmod D\) for both kinds. Impose
\(x\equiv0\bmod P\), so \(P\Vert A\).
At every other pending marker \(l\), the numbers \(P,C,D\)
are units by the avoidance conditions in both directions.
Choose \(x\) modulo \(l\) so that \(A\) is a nonzero square.
Indeed \(x^2-Dy^2=PC\) has \(l-1\) solutions in the split
case and \(l+1\) in the nonsplit case by the norm map,
and at most two have \(y=0\). At each designated prime
choose \(x\) to avoid the at most two roots of \(x^2-PC\).

Use the proof of Lemma~\ref{lem:free123} with one extra
condition on \(q_i,q_*\). They must split completely in
\(\Q(\sqrt{PC})\) and avoid the factors of \(2DPC\).
This quadratic field is unramified at every designated
prime, so the valuation argument proving independence of
\(m_i,1-m_i\) in Lemma~\ref{lem:primes122} still applies
over \(J_i^*(\sqrt{PC})\). At each of these new primes
choose a simple root of \(x^2-PC\) and lift it modulo the
prime square to have valuation exactly one. All congruences
are now compatible. Take \(x>\sqrt{PC}\), and compare lists
as before, changing \(q_*\) on rejection. Thus the step is
effective, preserves the cubic points and supplies
\(y=\sqrt A\) in \eqref{eq:norm123}. Finally impose a
nonsquare unit at \(P\) by Lemma~\ref{lem:free123},
preserving all other pending markers. These two steps
give \(U_P\).

At every extension in stage \(s\) require the height bound
to exceed \(2^s\) and the bounds on old decompositions in
the proof of Theorem~\ref{th:ell122}. Each stage still
terminates. The original services run in a fair queue,
and the inserted steps preserve every active list, so the
proofs of effective Northcott and the partitions by outputs
carry over. The quartic lift uses only the stated properties
of those cubics and parameters. The construction consults
only finite initial parts of the enumeration.

If a marker never activates it is split from its assignment
onwards and also in the layer at assignment. When it splits
completely in \(E\), the local field in \(EL\) is then
\(\Q_P\). Since \(D\) is a nonsquare unit, every nonzero
\(x^2-Dy^2\) has valuation \(2\min(v_P(x),v_P(y))\),
where \(v_P(0)=+\infty\). But \(PC(1-Dz^2)\) is nonzero
of valuation \(1+2\min(0,v_P(z))\). This contradiction
proves the last claim.
\end{proof}

\begin{example}\label{ex:mark123}
As a calculation of the local conditions take \(P=13\),
\(D=2\), \(C=15\) and \(x=13\cdot 3=39\).
Then \(A=(1521-195)/2=663=13\cdot51\).
At another pending marker \(17\) this particular value
would vanish modulo \(17\). Taking \(x=65\) instead gives
\(A=2015=13\cdot155\equiv9\bmod17\), so the second
choice keeps \(17\) split. For \(m=10\) we have
\(1-m\equiv4\bmod13\), and \(h=171\) gives
\(d(h)/13^2=173\equiv4\bmod13\) and \(B_m(h)\equiv3\bmod13\).
These are computations of separate local tests, without
the global list comparisons of the construction.
\end{example}

\section[Degrees of quadratic solubility]{Degrees of quadratic solubility over the same tower}
\label{sec:dec123}

\begin{theorem}\label{th:dec123}
Let \(W,L\) be as in Theorem~\ref{th:mark123}. For every
number field \(E\), set \(K=EL\) and
\(A=\mathcal O_{K,S}\) for any finite set \(S\) of finite
places of \(E\). The following hold.
\begin{enumerate}
\item For each \(r\ge3\), \(\mathcal Q_r(A)\) is many-one
equivalent to \(\mathcal C(W)\). This remains true for
nondegenerate quadratic parts in exactly \(r\) variables
with integer coefficients, even on smooth geometrically
integral equations. The upper reduction also works for the
union over \(r\ge3\).
\item Over the field \(K\), \(\mathcal Q_2(K)\) and
\(\mathcal Q_3(K)\) are many-one equivalent to
\(\mathcal C(W)\), with the same restrictions allowed.
The problem for all single quadratics over \(K\) has this
same many-one degree. For rank at least four over \(K\)
it is decidable.
\item For every unital ring
\(\mathcal O_L\subseteq R\subseteq K\), \(\mathcal C(W)\)
reduces to each of \(\mathcal Q_2(R),\mathcal Q_3(R)\) by
the same smooth integer equations for fixed \(E\). With
decidable membership of \(R\), these two problems are
computably enumerable complete when \(W\) is.
Over every \(\mathcal O_L\subseteq R\subseteq L\) the
binary lower reduction can use the single equation
\(x^2-2y^2=P\) with only the prime \(P\) varying.
All lower reductions can be chosen injective.
\end{enumerate}
All equivalences are for fixed \(E,S\). The upper procedure
in (1) is uniform in \(E,S\) by a finite nonadaptive set of
queries to \(W\). For \(S=\varnothing\) the many-one
reduction itself is uniform.
\end{theorem}

Thus over the full ring of integers one can prescribe any
computably enumerable Turing degree for the nondegenerate
three- and four-variable quadratic problems simultaneously.
In particular \(W=\varnothing\) gives decidability for both
of them. In the same ring the cubic representations from
Theorem~\ref{th:ell122} remain available. The upper reduction
in (1) does not decide the unrestricted binary norm problem
over \(A\).

\subsection{Local tests and their dependence on the markers}

Let \(J\) be a finite layer with \(E\) adjoined, containing
all coefficients. We can find it by enumeration. Let \(v\)
be a finite place of \(J\) over \(p\). Every completion of
\(K\) above \(v\) is the same local field over \(J_v\), namely
\(J_v L_p\) in an algebraic closure of \(\Q_p\). Indeed all
the generators after \(J\) are square roots of positive
rational numbers. This also shows that every real place
stays real. Above any finite list of rational primes all
these local fields are attained at a single finite layer,
since each is generated by finitely many of the roots.
One need not compute that layer for the decision.

We will use local tests of existence, including isotropy
and membership of an affine lattice. Each is preserved by
extension to a larger completion with the same defining
data. At a marker \(P\) carry out the test both in \(J_v\)
and in \(J_v U_P\). If it succeeds already in the first
field, it contributes no condition. If it fails even in
the second field, the answer to the test is negative.
Otherwise its value is exactly the answer to the marker
input. The other primes have known local fields by
Theorem~\ref{th:mark123}. In this rule the first field may
already be enlarged by roots added after activation. In
that event the rule is still valid, since at an inactive
marker the entire tower over \(\Q\) is split.

All the finite local tests here are effective. One may
use number field arithmetic with the indicated completions,
adjoining square roots of rational representatives for the
required local classes and selecting a place extending \(v\).
For isotropy of a nondegenerate form use a primitive vector
over the valuation ring, and for a nonzero target over a
local field use isotropy after adjoining the negative of
the target as a coefficient. A zero with last coordinate
zero makes the original form isotropic and hence universal.
For integral tests on a compact open lattice coset use
successive reduction and Hensel lifting at a smooth point.
Failure has a finite certificate by compactness. For the
cone at target zero test the origin separately. If the
origin lies in the coset, any nonzero isotropic vector can
be scaled into it. Otherwise every solution is smooth.
These tests also follow from the local algorithms of
Koprowski and Czoga{\l}a~\cite{Quad51} and elementary
lattice calculations.

\subsection{The local criterion in rank at least three}

First consider a polynomial whose linear part is nonzero
on the radical. There is an integral direction \(b\) in
the radical such that translating by \(zb\) changes the
value by \(\lambda z\) with \(\lambda\ne0\). Clear fixed
denominators so that the polynomial and \(\lambda\) are
integral. Solubility in \(A\) is equivalent to the local
integral tests at the places of \(\lambda\) outside \(S\).
Indeed use a common finite layer attaining the completions
above those primes. By the Chinese remainder theorem choose
an integral vector whose value is zero modulo \(\lambda\)
outside \(S\), and cancel the error by translation. The
local tests themselves need only reduction modulo \(\lambda\).

In the remaining case write the equation as
\[
               q(y)=c,\qquad y=B x+t ,
\]
where \(q\) is nondegenerate of rank \(r\), \(B\) has full
row rank and all data are integral over \(J\), after fixed
scalings. Over a finite layer \(J'\supseteq J\) the exact
range of \(y\) is the coset
\[
 t+B\mathcal O_{J',S}^n .
\]
Membership for a given \(y\) is equivalent to membership
at all finite places outside \(S\), by localisation of
finitely generated modules over a Dedekind domain. It is
unchanged on further extension for an old \(y\). Indeed
at each place one can diagonalise the lattice over the
valuation ring, and the divisibility tests descend. Thus
this coset imposes a compact open condition outside \(S\)
and no condition at \(S\) or infinity. Away from a finite
list it is the full integral lattice, as seen from a
nonzero maximal minor of \(B\).

Include among the exceptional primes those below \(S\),
the dyadic primes, the supports of this minor and the
determinant of \(q\), and the support of \(c\) when it is
nonzero. Take all places over each such rational prime.
At all other finite places reduction of the form in at
least three variables represents every target smoothly,
including zero with a primitive vector. Use a hyperbolic
plane over the residue field and Hensel lifting. We may
therefore pass for the existence proof to a finite layer
realising all exceptional completions. Require also the
corresponding real and complex conditions.

If \(c=0\), first test whether \(y=0\) belongs to the coset.
Otherwise require a nonzero point at every place in the
indicated local domain. These tests are sufficient.
Indeed the Hasse--Minkowski theorem gives a point on the
smooth projective quadric, and weak approximation gives a
nonzero vector in the prescribed neighbourhoods at the
exceptional finite places. For weak approximation use the
rational parametrisation by projection from a point, moving
the local points to the dense open chart and approximating
the scalars as well. Multiply by a positive rational integer
close to one at all exceptional primes and clearing the
remaining denominators. This preserves the equation and
puts the vector in the required coset.

Suppose \(c\ne0\) and \(q\) is isotropic at an infinite
place or at a place over \(S\) in the final completions.
We claim that the local tests suffice in this case too.
Take the local points over the finite layer just chosen.
Select such an isotropic place \(v_0\). To apply integral
approximation, multiply all local vectors by a common
positive rational integer \(d\) supported below \(S\)
to clear any denominators at places above \(S\), and
use the target \(d^2c\). At places over the same rational
primes outside \(S\), impose approximation sufficiently
close to the scaled points to allow division back by \(d\).
This also applies to all the other exceptional places
outside \(S\).

For \(r\ge4\), Theorem 6.1 of Colliot-Th\'el\`ene and
Xu~\cite{CTX}, representing the unary form
\(\langle d^2c\rangle\), gives an integral point away
from \(v_0\) with these approximations. For \(r=3\) pass
to one further quadratic step of the tower, available
because \(K\) is infinite of multiquadratic type over \(E\).
Take at every place the image of the local point below it.
Theorem 6.3 of~\cite{CTX} applies to this new family. To
check its condition (iii), fix a rational point over the
old layer, which exists by the local tests and
Hasse--Minkowski. The local norm classes in that theorem
are functorial for field extension, being the fibres of
the same torsor based at the chosen point. Explicitly, with
\(\delta=-\det(q)d^2c\) modulo squares, the contribution
of a local class \(a_v\) is the invariant of
\((\delta,a_v)\). After extension the invariant is multiplied
by the local degree. The sum of the local degrees above
each place is two. Hence each old contribution, of order
dividing two, gives total contribution zero upstairs.
If \(\delta\) becomes square the condition is empty.
This argument tests the obstruction over the new field
itself. At any place over \(v_0\) the form remains
isotropic. Approximation now gives a point as before.
Dividing by \(d\) and lifting from the coset gives the
required solution.

Finally suppose \(c\ne0\) and \(q\) is anisotropic at
all infinite places and all places over \(S\). All
embeddings are real and the form is definite at each.
This gives effective bounds for all conjugates of \(y\).
At the places over \(S\), use the denominator argument
of Proposition~\ref{prop:lower122}. If \(B_0\) is the
symmetric matrix of \(q\), choose \(M\) making \(MB_0\),
\(M(2B_0)^{-1}\) and \(Mc\) integral. At a vector of
norm exceeding \(|M|_v^{-3}\), division by a largest
coordinate and Hensel lifting yield a nonzero isotropic
vector, impossible here. Thus \(M^3y\) is integral
everywhere and has effectively bounded height. Effective
Northcott in \(K\) gives a finite list. Test each candidate
for the equation and coset membership in its own finite
layer. This step bounds only the projected coordinates.
It needs no finiteness promise on the original solutions.

\subsection{The reductions}

\begin{proof}[Proof of Theorem~\ref{th:dec123}]
For a fixed \(E,S\), the answers at markers under \(S\)
are finitely many constants. With these fixed, the choice
between the last two cases of the local criterion is
computable, since the coefficient layer and the local data
are effective. In the bounded case the search is computable
without any more queries. In the other cases the remaining
tests are a finite conjunction of individual marker
conditions and computable predicates. Combine the former
by taking the union of their finite input sets, returning
\(\bot\) on any constant failure. This proves the upper
reduction in (1). If \(S\) varies, include the markers
below \(S\) among the queries. The finite list for the
bounded case can be computed independently of their answers
whenever the form is definite at every embedding. Thus
the choice and the tests together need only a truth table.

For the field case eliminate the radical and complete the
square. Rank one reduces to root tests by effective
Northcott. A nonzero target for a nonsingular part of
rank two or three reduces to isotropy of the enlarged form
over a sufficiently large layer by Hasse--Minkowski.
All but the finitely many exceptional places are automatic,
and the remaining tests are again a conjunction. For
rank at least four the enlarged form has dimension at
least five and is isotropic at all finite places over the
coefficient field already. Only the real tests remain.

For the lower reductions choose a marker \(P\) for \(I\)
splitting completely in \(E\), away from \(S\). The
repeated schedule permits this effectively. For injectivity process the inputs in their effective
order and use a fresh, increasing prime at each input.
The coefficient \(D\) and the constant \(PC\) recover
\(P\) within each kind, so use just the first kind for
general \(E\) and the second kind for the fixed norm over
\(L\). The binary
and ternary equations of Theorem~\ref{th:mark123} give
(3) and the two field lower bounds. For (1) use the
different equation
\begin{equation}\label{eq:rank123}
           x^2-Dy^2+P^2\sum_{i=1}^{r-2}z_i^2=PC .
\end{equation}
The affirmative witness works with every \(z_i=0\).
At a negative marker, integrality at \(P\) makes
\(PC-P^2\sum z_i^2\) have valuation one, impossible
for the norm. In all cases the homogeneous part has
full rank and the target is nonzero, so the affine
quadrics are smooth and geometrically integral by the
rank of the homogenisation. This proves every lower bound.
\end{proof}

\begin{example}\label{ex:rank123}
For the local data of Example~\ref{ex:mark123}, the two
ternary tests are
\[
 x^2-2y^2=195(1-2z^2),\qquad
 x^2-2y^2+169z^2=195 .
\]
The first has no point over \(\Q_{13}\). The second has
no integral point there, but over the field one can take
\(z=1/13\) and represent \(194\) by the norm. Indeed
\(194\equiv12\equiv5^2\bmod13\), and Hensel lifting with
\(y=0\) suffices. Both have the integral solution
\((65,\sqrt{2015},0)\) over the displayed quadratic
extension. This explains why the field and ring reductions
use different equations.
\end{example}

If \(W\) is computably enumerable complete, two variables
and degree two are simultaneously minimal for undecidability
without a promise over \(\mathcal O_L\). One variable is
decidable by the root test, and one linear equation is
decidable by ideal membership, which descends to the
coefficient layer. Under the finite-solution promise the
minimum degree rises to three by
Corollary~\ref{cor:frontier122}. With the additional
bounded projection condition in at least three variables
it rises to four by Proposition~\ref{prop:projection123f}
and Theorem~\ref{th:lift123f}. All three assertions use
a single ring.

\subsection{All integer targets of one binary equation}

\begin{theorem}\label{th:density123}
Given \(W\) and a rational \(\epsilon>0\), one can take
the field \(L\) in Theorems~\ref{th:mark123}
and~\ref{th:dec123} with the following additional properties.
Let \(\mathcal B\) be the set of markers \(P\) with negative
input for which \(2\) is a nonsquare modulo \(P\).
Let \(L'/L\) be any finite extension of odd degree, including
degree one. For every unital ring
\(\mathcal O_L\subseteq R\subseteq L'\) and every
\(n\in\mathbb Z\setminus\{0\}\),
\begin{equation}\label{eq:normall123}
  (\exists x,y\in R)\ x^2-2y^2=n
  \quad\Longleftrightarrow\quad
  v_P(n)\ \text{is even for all }P\in\mathcal B .
\end{equation}
Zero is represented. For \(n\in\Q^\times\) the same criterion
holds with the additional requirement \(n\in R\).

For integer inputs the represented set is many-one
equivalent to \(\mathcal C(W)\), independently of \(R,L'\).
The lower reduction is injective and uses only positive
prime inputs. The natural density of the represented
positive integers exists and equals
\begin{equation}\label{eq:density123}
       \delta=\prod_{P\in\mathcal B}\frac P{P+1}
                 >1-\epsilon .
\end{equation}
The real number \(\delta\), given by rational approximations
with certified errors tending effectively to zero, has
exactly the Turing degree of \(W\).
\end{theorem}

\begin{proof}
We refine the construction of Theorem~\ref{th:mark123}.
Take all designated primes congruent to \(1\bmod 8\).
This is a splitting condition with finitely many exclusions
at each choice. In the order of assignment choose the
markers \(P_1,P_2,\ldots\) with
\[
         P_1>2/\epsilon,\qquad P_{j+1}>8P_j .
\]
The previous existence proofs allow these extra size
requirements. Keep all original services. We now arrange
that every positive prime \(p\notin\mathcal B\) is
represented over \(\mathcal O_L\).

The prime two is \(2^2-2\). An odd prime split in
\(\Q(\sqrt2)\) is represented over \(\mathbb Z\).
Indeed \(\mathbb Z[\sqrt2]\) is Euclidean for the absolute
norm. Rounding the two rational coordinates of a quotient
to nearest integers gives an error of absolute norm at
most \(1/2\). Generate the ideal of index \(p\) defined by
reducing \(\sqrt2\) to a root modulo \(p\), and correct
the sign of the norm with \(1+\sqrt2\) if necessary.
This covers the designated primes.

For each remaining odd prime \(p\) which is not a marker
do one extra step at stage \(s=p\). For an inert marker
of the first kind do it upon activation, after completing
the original activation and removing \(p\) from the pending
list. For one of the second kind the activation already
supplies the required point.
In the extra step seek
\[
          A=(x^2-p)/2,\qquad x\text{ odd},\quad x>\sqrt p .
\]
No designated prime equals \(p\). At each designated prime
require \(A\) to be a unit, and at every pending marker
require a nonzero square residue. The latter is possible
by the count for \(x^2-2y^2=p\) over the residue field,
since \(p\) is a unit there. Choose the auxiliary primes
of Lemma~\ref{lem:free123} also split in \(\Q(\sqrt p)\)
and away from \(2p\). The new field \(\Q(\sqrt p)\) is
unramified at every designated prime, so the proof with
\(\sqrt{PC}\) applies verbatim. At each auxiliary prime
make \(x^2-p\) have valuation one. The Chinese remainder
theorem, the comparisons of lists and the height test
therefore give a permissible step adjoining \(\sqrt A\).
All future assignments respect this enlarged layer.
In particular this step introduces only the same type of
fresh odd ramification used to keep \(\sqrt2\) out of \(L\).

Now assume the right side of \eqref{eq:normall123}.
Use the representations just proved, the norm \(-1\) of
\(1+\sqrt2\), and the trivial representations of squares.
The identity
\[
 (x^2-2y^2)(a^2-2b^2)=(xa+2yb)^2-2(xb+ya)^2
\]
gives an integral representation over \(\mathcal O_L\).
Conversely a prime in \(\mathcal B\) has \(L_P=\Q_P\), so
each nonzero represented value over \(L\) has even valuation
there. A representation over \(L'\) implies one over \(L\).
Indeed \(\sqrt2\notin L'\) by odd degree. Take the norm
of \(x+y\sqrt2\) down to \(L(\sqrt2)\) from \(L'(\sqrt2)\).
Its norm to \(L\) is \(n^{[L':L]}\), by transitivity.
Divide the element in \(L(\sqrt2)\) by
\(n^{([L':L]-1)/2}\) to obtain norm \(n\). This proves
necessity. For reduced \(n=a/b\in R\), B\'ezout gives
\(1/b\in R\). Apply the integer criterion to \(ab\) and
divide both coordinates by \(b\).

Send zero to the empty set. For a nonzero integer inspect
only prime divisors with
odd exponent. For each which is a marker inert in
\(\Q(\sqrt2)\), require its input to be affirmative.
The union of these finitely many inputs, with \(\bot\)
absorbing, proves the upper reduction. For the converse
choose successive markers of the second kind as in the
proof of Theorem~\ref{th:dec123}. No membership test for
the intermediate ring is used.

For a single \(P\) the density of even valuation is
\((1-P^{-1})\sum_{k\ge0}P^{-2k}=P/(P+1)\).
For finitely many primes multiply these densities by
the Chinese remainder theorem, truncating the valuations
and then letting the truncation tend to infinity.
The proportion of positive integers up to any bound
divisible by at least one marker beyond \(P_j\) is at most
\[
               \sum_{k>j}P_k^{-1}<1/(7P_j).
\]
This proves the density formula, the lower bound by
\(\sum_{k\ge1}P_k^{-1}<8/(7P_1)\), and computability
of \(\delta\) from \(W\).

For the reverse computation, recover membership in
\(\mathcal B\) in marker order. Divide \(\delta\) by
the product of the previously recovered factors.
If \(P_j\notin\mathcal B\), the quotient differs from
one by less than \(1/(7P_j)\). If \(P_j\in\mathcal B\),
it differs by at least \(1/(P_j+1)\). These disjoint
bounds decide the next bit from a sufficiently accurate
approximation. A marker of the second kind for each
singleton now decides \(W\).
\end{proof}

\begin{example}\label{ex:normall123}
If \(13\) is a negative marker and \(2\) is nonsquare
there, the targets \(13\) and \(13^3\) fail, but \(13^2\)
is represented by \((13,0)\). The factor in the density is
\(13/14\), which is the sum of the densities at valuations
\(0,2,4,\ldots\). This example concerns one local factor.
The prime choices in the construction depend on the
requested density bound.
\end{example}

\subsection{A spectrum for one quadratic equation}

\begin{theorem}\label{th:spect123}
As \(K\) ranges over totally real multiquadratic extensions
of \(\Q\), the pairs
\[
  \big(\deg_T\operatorname{Root}(K),\
       \deg_T\mathcal H_{2,2}(K)\big)
\]
are exactly the degrees of pairs \(B,V\) with \(V\)
computably enumerable in and above \(B\). The same statement
holds with \(\mathcal H_{\infty,2}\) in place of
\(\mathcal H_{2,2}\).

Each pair is realised simultaneously by one such \(L\).
For this realisation the following also have degree
\(\deg_T V\).
\begin{enumerate}
\item The set of positive primes represented by \(x^2-2y^2\)
over \(L\), the set of represented positive integers, and its
natural density, which can be required to exceed \(1-\epsilon\)
for any prescribed rational \(\epsilon>0\).
\item The corresponding sets and density over \(\mathcal O_L\).
\item Solubility over \(\mathcal O_L\) of nondegenerate
quadratics with integer coefficients in each fixed arity
\(r\ge3\).
\end{enumerate}
Writing \(\operatorname{HTP}\) for unrestricted solubility
with integer coefficients and \(B'\) for the Turing jump,
one can also require
\[
 V\le_T\operatorname{HTP}(L)\le_T B',
 \qquad\operatorname{HTP}(\mathcal O_L)\equiv_T B'.
\]
The latter degree is already attained by single equations
of degree at most three in at most two variables.
\end{theorem}

Ganz~\cite[Theorem 5.2(3)]{Ganz103} obtains the degree
pairs for unrestricted equations on algebraic fields.
Here the second problem is restricted to single quadratics,
and the realisations are totally real multiquadratic.
We do not assert \(\operatorname{HTP}(L)\equiv_T V\) for
all intermediate degrees.

\begin{proof}
For necessity, normality makes membership in \(K\) inside a
computable algebraic closure decidable from its root set.
Apply the oracle to the minimal polynomial of the candidate.
Thus either problem can be enumerated with this oracle.
Conversely factor the input to the root problem over \(\Q\)
and test each irreducible factor. Its root field must be
Galois with elementary abelian group of exponent dividing
two, since every finite subextension of \(K\) has that
property. Both conditions are effective by computing the
splitting field and the group. If they hold, compute the
quadratic subfields by taking fixed fields of subgroups of
index two. Their compositum is the root field because the
intersection of these subgroups is trivial. The rational
case is automatic. Membership of each quadratic subfield
is a test \(x^2=a\) for a squarefree integer \(a\).
This proves the lower reduction, including for
\(\mathcal H_{2,2}\). The zero and constant polynomials
are immediate.

For sufficiency run the construction of
Theorem~\ref{th:density123} relative to \(B\), using
\(V\) for \(W\). Number stages by \(s=1,2,\ldots\).
At stage \(s\) simulate the first \(s\) steps of a fixed
enumeration of \(V\) with oracle \(B\), suspending that
simulation before any query of index at least \(s\).
Restart it at every stage. Every actual output eventually
appears, since the computation up to it makes only finitely
many queries. In the cubic queue also include programs with
oracle \(B\), using the same truncation at each stage and
queuing only newly seen outputs, with a fair order of service.
The proofs about a single service use only finite data.

Before querying the new bit \(B(s-1)\), insert one extra
marker of the second kind at the very beginning of the
stage. Choose its prime \(P\) by the usual rules,
including the growth and avoidance conditions. Compute,
without committing to either branch, the first radicand
\(A=(x^2-P)/2\) of its prospective activation, including
all the list comparisons. Make every search deterministic
by fixing the order of trials. We have \(P\Vert A\).
If \(s-1\in B\), activate the marker immediately with
this choice and complete the local enlargement. Otherwise
keep it pending forever. These extra markers use the
same local conditions as the ordinary ones, but their
answers are assigned by the new bits. They are never
processed by the enumeration of \(V\).
Continue with the original stage using only bits of index
less than \(s\). The height conditions apply also to the
inserted steps. At the first insertion the base field is
\(\Q\), and no active lists need comparison.

The construction and the height search are computable
in \(B\), so \(\operatorname{Root}(L)\le_T B\).
Conversely, knowing the earlier bits we can replay the
construction up to this choice of \(P,A\). The polynomial
\(X^2-A\) has a root in \(L\) precisely on the affirmative
branch. On the other branch \(L_P=\Q_P\) and \(P\Vert A\).
This recovers \(B\) inductively from the root set.
The same induction recovers \(B\) using just the prime
norm tests, since \(P\) is represented exactly on the
affirmative branch. With \(B\) recovered we can find
ordinary markers of the second kind for all singleton
inputs of \(V\). Their answers recover \(V\).

Conversely an oracle for \(V\) computes \(B\) and answers
all marker questions. The local tests and bounded searches
in Theorem~\ref{th:dec123} thus give the upper bounds for
both quadratic problems and the stated integral problems.
For their integral lower bounds use \eqref{eq:rank123}
at the same extra and ordinary markers with \(D=2,C=1\).
The parity proof of Theorem~\ref{th:density123} applies
to both kinds of answers without change. It also computes
the density from \(V\). To recover the answers from the
density, use the same separated intervals as before in
assignment order. At the start of each stage the earlier
bits determine the next extra prime. Its decoded answer
supplies the only new bit needed to find all the other
primes of this stage. No future oracle bit is used in
that replay. Thus the density computes \(B\) and then
\(V\).

Finally both unrestricted problems are enumerable in
\(B\). The prime tests give the lower bound for the field.
For the integer ring, the tests \(X^2=A\) also recover \(B\)
because the adjoined roots are integral. With that oracle,
compute the cubic parameters for a program printing one
value if a specified computation with oracle \(B\) halts,
and none otherwise. Its integral solubility decides the
corresponding bit of \(B'\), by the partition into finite
sets of witnesses in Theorem~\ref{th:ell122} with the
enlarged queue. These queries use at most two variables
and degree at most three.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}